\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}\usepackage[margin=2.4cm]{geometry}
\newtheorem{lemma}{Lemma}\newtheorem{prop}[lemma]{Proposition}\newtheorem{thm}[lemma]{Theorem}\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{remark}\newtheorem*{rules}{Computation rules}
\newcommand{\F}{\mathbb F}
\title{A half-digit identity, affine alphabets, and the Mesirov--Sweet property for denominators with two prime factors}
\author{David Niedbala Giraudin\\ \small Independent researcher, France\\ \small ORCID 0009-0009-1526-1178}
\date{28 December 2026}
\begin{document}\maketitle
\begin{abstract}
Let $A=\F_2[T]$. Mesirov and Sweet (1987) proved that every irreducible $g\in A$ of degree at least $2$ is the denominator of a reduced fraction whose partial quotients all have degree $1$, and conjectured that every $g$ of degree at least $2$ is the denominator of a reduced fraction whose partial quotients have degree at most $2$. Writing $x=x_0^2+Tx_1^2$, we prove the identity $fg=\sum_i a_i\,q_{i-1}^2$ for the continued fraction of $g/f$, and deduce that for five alphabets of letters of degree $1$ or $2$ (including $\{T,T+1\}$) the set of numerators $f$ for which all partial quotients of $g/f$ lie in the alphabet is an affine subspace of $\F_2^{\deg g}$, cut out by an explicit affine equation. We give a solvability criterion for this equation in terms of residues of $t/(\rho g)$ at the prime divisors of $\rho g$, where $\rho$ is a fixed polynomial attached to the alphabet. As an application we prove the Mesirov--Sweet conjecture for every $g$ coprime to $T(T+1)$ with at most two distinct irreducible factors; for a product of two distinct non-linear irreducibles that has an expansion with linear partial quotients, existence under the same condition is due to Petit and Quisquater (2010), and the new cases are the powers and the denominators that need partial quotients of degree $2$. Nothing in this note has been checked by a third party; prior art has only been searched in a targeted way.
\end{abstract}

\noindent\textbf{Status.} Lemma~\ref{tel}, Proposition~\ref{crit}, Theorems~\ref{five}, \ref{A}, \ref{B} and Corollary~\ref{mixed}: PROVED (proofs written below). Section~6: VERIFIED BY COMPUTATION. Nothing has been checked by a third party. For the alphabet $\{T,T+1\}$ the subject is classical (Baum--Sweet, Niederreiter, Mesirov--Sweet, Blackburn, Lauder), and a residue criterion for that alphabet appears in~\cite{NG}. The groups of partial quotients underlying Theorem~\ref{five} are tabulated by Lauder~\cite{LActa} for infinite continued fractions (see the remark after Theorem~\ref{five}), and part of Theorem~\ref{B} is due to Petit and Quisquater~\cite{PQ} (see the paragraph after Theorem~\ref{B}). For the rest, prior art has only been searched in a targeted way. \textbf{This note does not prove the Mesirov--Sweet conjecture for all $g$}: Theorem~\ref{B} proves it for the $g$ coprime to $T(T+1)$ having at most two distinct irreducible factors.

\section{Notation}
$A=\F_2[T]$. Every $x\in A$ can be written uniquely as $x=x_0^2+Tx_1^2$ with $x_0,x_1\in A$; the maps $x\mapsto x_0$, $x\mapsto x_1$ are additive, and $(xs^2)_j=x_js$ for $s\in A$, $j=0,1$. A \emph{letter} is a polynomial of degree $1$ or $2$. For a sequence $a_1,\dots,a_r$ of polynomials of degree $\ge1$ put $q_{-1}=0$, $q_0=1$, $q_i=a_iq_{i-1}+q_{i-2}$; thus $q_i=K(a_1,\dots,a_i)$ is the continuant of the prefix. If $g=q_r$ and $f=q_{r-1}$, then $\deg f<\deg g$, $\gcd(f,g)=1$, and $a_r,a_{r-1},\dots,a_1$ are the partial quotients of $g/f$; every coprime pair $(f,g)$ with $\deg f<\deg g$ arises in this way, in exactly one way. For $g$ of degree $\ge1$ we say that $g$ is \emph{reached by} an alphabet $W$ if $g=K(w)$ for a word $w$ over $W$.

\section{The identity}
\begin{lemma}[half digits]\label{tel} With the notation above,
\[fg=\sum_{i=1}^ra_i\,q_{i-1}^2,\qquad (fg)_0=\sum_{i=1}^ra_{i,0}\,q_{i-1},\qquad (fg)_1=\sum_{i=1}^ra_{i,1}\,q_{i-1},\qquad f+g+1=\sum_{i=1}^ra_i\,q_{i-1}.\]
\end{lemma}
\begin{proof} $q_iq_{i-1}=a_iq_{i-1}^2+q_{i-1}q_{i-2}$; summing over $i=1,\dots,r$ gives the first identity, since $q_0q_{-1}=0$. The next two follow by taking the parts of index $0$ and $1$: $(a_iq_{i-1}^2)_j=a_{i,j}q_{i-1}$. Finally $\sum a_iq_{i-1}=\sum(q_i+q_{i-2})=q_r+q_{r-1}+q_0+q_{-1}$ in characteristic $2$.
\end{proof}

\section{Affine criterion}
For $\mu,\nu\in A$ and $a,f,g\in A$ put
\[D_{\mu,\nu}(a)=a+\mu a_0+\nu a_1,\qquad R_{\mu,\nu}(f,g)=f+g+1+\mu\,(fg)_0+\nu\,(fg)_1 .\]
$D_{\mu,\nu}$ is additive, and for fixed $g$ the map $f\mapsto R_{\mu,\nu}(f,g)$ is $\F_2$-affine.

\begin{prop}[criterion]\label{crit} Assume: \emph{(H) for every $a$ of degree $\ge1$, either $D_{\mu,\nu}(a)=0$ or $1\le\deg D_{\mu,\nu}(a)\le\deg a$.} Let $g$ have degree $d\ge1$ and $f$ degree $<d$.
\begin{itemize}
\item[(a)] If $\gcd(f,g)=1$, then $R_{\mu,\nu}(f,g)=\sum_iD_{\mu,\nu}(a_i)\,q_{i-1}$, and the nonzero terms have pairwise distinct degrees: the term of index $i$ has degree in $(\deg q_{i-1},\deg q_i]$. Hence $R_{\mu,\nu}(f,g)=0$ if and only if all $a_i$ lie in the kernel of $D_{\mu,\nu}$; otherwise $\deg R_{\mu,\nu}(f,g)=\deg D_{\mu,\nu}(a_{i^*})+\deg q_{i^*-1}$, where $i^*$ is the largest index with $D_{\mu,\nu}(a_{i^*})\ne0$.
\item[(b)] If $\gcd(f,g)\ne1$, then $R_{\mu,\nu}(f,g)\ne0$.
\end{itemize}
In particular the set of $f$ of degree $<d$, coprime to $g$, such that all partial quotients of $g/f$ lie in $\ker D_{\mu,\nu}$, is the affine subspace $\{f:R_{\mu,\nu}(f,g)=0\}$ of $\F_2^d$; its cardinality is $0$ or a power of $2$.
\end{prop}
\begin{proof} (a) The formula follows from Lemma~\ref{tel} by linear combination. If $D_{\mu,\nu}(a_i)\ne0$, the term of index $i$ has degree $\deg D_{\mu,\nu}(a_i)+\deg q_{i-1}$, which lies between $\deg q_{i-1}+1$ and $\deg a_i+\deg q_{i-1}=\deg q_i$ by (H). These intervals are disjoint, so no cancellation occurs. (b) Let $h=\gcd(f,g)$, $f=hf'$, $g=hg'$. Since $(h^2x)_j=hx_j$, we get $R_{\mu,\nu}(f,g)=h\,(R_{\mu,\nu}(f',g')+1)+1$, which can vanish only if $h$ divides $1$.
\end{proof}

\begin{thm}[five alphabets]\label{five} Hypothesis (H) holds for the five pairs $(\mu,\nu)$ of the table, and the kernel of $D_{\mu,\nu}$, restricted to polynomials of degree $\ge1$, is the alphabet shown.
\begin{center}\begin{tabular}{llll}\toprule
name&$(\mu,\nu)$&alphabet (kernel in degree $\ge1$)&value $\delta$ of $D_{\mu,\nu}$ on the other letters\\\midrule
$P$&$(1,\,T)$&$\{T,\ T+1\}$&$T^2+T$\\
$A_1$&$(T,\,T)$&$\{T,\ T^2,\ T^2+T\}$&$T+1$\\
$A_2$&$(T+1,\,T)$&$\{T,\ T^2+1,\ T^2+T+1\}$&$T$\\
$A_3$&$(T,\,1)$&$\{T+1,\ T^2,\ T^2+T+1\}$&$T+1$\\
$A_4$&$(T+1,\,0)$&$\{T+1,\ T^2+1,\ T^2+T\}$&$T$\\\bottomrule\end{tabular}\end{center}
Consequently, for each of these alphabets $W$ and every $g$, the set of $f$ such that $f/g$ is reduced and all partial quotients of $g/f$ lie in $W$ is an affine subspace of $\F_2^{\deg g}$, with equation $R_{\mu,\nu}(f,g)=0$; the number of words over $W$ with continuant $g$ is $0$ or a power of $2$.
\end{thm}
\begin{proof} In all five cases $\deg\mu,\deg\nu\le1$. If $\deg a\ge3$, then $\deg(\mu a_0)\le1+\lfloor\deg a/2\rfloor<\deg a$ and $\deg(\nu a_1)\le1+\lfloor(\deg a-1)/2\rfloor<\deg a$, so $\deg D_{\mu,\nu}(a)=\deg a$. For the six letters, $(a_0,a_1)$ equals $(0,1)$ for $T$, $(1,1)$ for $T+1$, $(T,0)$ for $T^2$, $(T+1,0)$ for $T^2+1$, $(T,1)$ for $T^2+T$, $(T+1,1)$ for $T^2+T+1$; direct computation of $a+\mu a_0+\nu a_1$ gives $0$ on the alphabet shown and the value $\delta$ of the table on the other letters. In every case $\delta$ has degree $1$ or $2$, at most the degree of the letter, and is not constant: (H) holds. The conclusion is Proposition~\ref{crit}.
\end{proof}

\noindent\textbf{Relation to Lauder's groups.} For $u\in A$ let $G(u)$ be the set of $v\in A$ such that $v^2+uv$ has only monomials of odd degree; it is an additive group. A direct computation from $v=v_0^2+Tv_1^2$ shows that $\ker D_{\mu,\nu}=G(u)$ with $u=T+1$ for $P$, $u=T^2+T$ for $A_1$, $u=T^2+T+1$ for $A_2$ and $u=T^2+1$ for $A_4$; the alphabet $A_3$ is the image of $A_2$ under $T\mapsto T+1$. Up to constants and the substitution $T\mapsto T+1$, these are groups tabulated by Lauder~\cite[Theorem~1 and Table~1]{LActa}, who treats, for infinite continued fractions of Laurent series over $\F_2$, the series all of whose partial quotients lie in such a group, in the line of the theorem of Baum and Sweet~\cite{BS} for $\{T,T+1\}$. The alphabets of Theorem~\ref{five} are therefore not new. What Proposition~\ref{crit} and Theorem~\ref{five} give is the finite counterpart: for a rational function with prescribed denominator $g$, membership becomes the explicit affine equation $R_{\mu,\nu}(f,g)=0$ in the numerator $f$, with the exact value of $R_{\mu,\nu}(f,g)$ when some partial quotients lie outside the group (Proposition~\ref{crit}(a), Corollary~\ref{mixed}); Theorem~\ref{A} then decides solvability by residues. For $\{T,T+1\}$, a finite criterion of this kind, through the kernel of $h\mapsto(T+1)h^2+h$ on $A/(g)$, is in Lauder's thesis~\cite[Prop.~3.16]{Lthesis}.

\begin{cor}[words with letters of degree $1$ or $2$]\label{mixed} Let $w=c_1\cdots c_r$ be a word all of whose letters have degree $1$ or $2$, $g=K(w)$, $f=K(c_1\cdots c_{r-1})$. For each of the five alphabets $W$ of Theorem~\ref{five},
\[R_W(f,g)=\delta_W\sum_{i\,:\,c_i\notin W}K(c_1\cdots c_{i-1}).\]
In particular, for $W=P$: $f+g+(fg)_0+T(fg)_1=1+T(T+1)\sum_{i\,:\,\deg c_i=2}K(c_1\cdots c_{i-1})$. The degree of $R_W(f,g)$ locates the last letter outside $W$: $\deg R_W(f,g)=\deg\delta_W+\deg K(c_1\cdots c_{i^*-1})$.
\end{cor}

Each alphabet $A_j$ has one letter of degree $1$ and two of degree $2$, so the number $n_d$ of words of degree $d$ satisfies $n_d=n_{d-1}+2n_{d-2}$, i.e.\ $n_d=(2^{d+1}+(-1)^d)/3$. As for $P$ ($2^d$ words), this is of the order of one word per polynomial: none of these alphabets can reach every $g$ on its own.

\section{Solvability criterion}
Let $W$ be one of the five alphabets, $(\mu,\nu)$ and $\delta$ as in Theorem~\ref{five}, and $\rho=T\mu^2+\nu^2$:
\begin{center}\begin{tabular}{lccccc}\toprule
alphabet&$P$&$A_1$&$A_2$&$A_3$&$A_4$\\\midrule
$\rho$&$T(T+1)$&$T^2(T+1)$&$T(T^2+T+1)$&$(T+1)(T^2+T+1)$&$T(T+1)^2$\\
$\delta/\rho$&$1$&$1/T^2$&$1/(T^2+T+1)$&$1/(T^2+T+1)$&$1/(T+1)^2$\\\bottomrule\end{tabular}\end{center}
Let $g$ be monic of degree $d\ge1$, $M=\rho g$, $m=\deg M$. Write $A_{<d}$ (resp.\ $A_{\le d}$) for the polynomials of degree $<d$ (resp.\ $\le d$), and
\[L_g:A_{<d}\to A_{\le d},\qquad L_g(f)=f+\mu\,(fg)_0+\nu\,(fg)_1,\]
so that $R_{\mu,\nu}(f,g)=L_g(f)+g+1$. For a Laurent series $F$ in $1/T$, $[T^{-1}]F$ denotes its coefficient of $T^{-1}$. For an irreducible $Q$ dividing $M$ and $t\in A$, put
\[\psi_Q(t)=[T^{-1}]\bigl(\text{the $Q$-primary part of the partial fraction decomposition of }t/M\bigr)\in\F_2 .\]
This is an $\F_2$-linear form in $t$, and $\sum_{Q\mid M}\psi_Q(t)=[T^{-1}](t/M)$, which vanishes as soon as $\deg t\le m-2$.

\begin{thm}[solvability]\label{A} For $t\in A_{\le d}$: there is $f\in A_{<d}$ with $L_g(f)=t$ if and only if $\psi_Q(t)=0$ for every irreducible $Q$ dividing $\rho g$. Moreover $\dim\ker L_g=\omega(\rho g)-2$, where $\omega$ counts distinct irreducible factors.
\end{thm}
\begin{proof} \emph{Adjoint.} For a Laurent series $k=\sum_jk_jT^j$ in $1/T$ and a polynomial $x=\sum_nx^{(n)}T^n$, one has $[T^{-1}](k\,x_1)=\sum_nx^{(2n+1)}k_{-1-n}=[T^{-1}](k^2x)$ and $[T^{-1}](k\,x_0)=\sum_nx^{(2n)}k_{-1-n}=[T^{-1}](Tk^2x)$. Hence, for $h\in T^{-1}\F_2[[T^{-1}]]$ and $f\in A_{<d}$,
\[[T^{-1}]\bigl(h\,L_g(f)\bigr)=[T^{-1}]\bigl(f\cdot\Theta(h)\bigr),\qquad\Theta(h)=h+\rho\,g\,h^2 .\]
\emph{Duality.} The pairing $(t,h)\mapsto[T^{-1}](th)$ between $A_{\le d}$ and $\Pi=T^{-1}\F_2[[T^{-1}]]/T^{-d-2}\F_2[[T^{-1}]]$ is perfect. The class of $h$ annihilates $\mathrm{Im}\,L_g$ if and only if the coefficients of $T^{-1},\dots,T^{-d}$ in $\Theta(h)$ vanish; this condition depends only on $h$ modulo $T^{-d-2}$, because $\deg\rho\le3$.

\emph{Representatives.} Every class of $\Pi$ can be written $x/M$ with $x\in A_{<m}$, and $x/M$, $x'/M$ have the same class if and only if $x-x'\in V_0:=A_{\le\deg\rho-2}$. One has $\Theta(x/M)=(x^2+x)/M$; if $r$ is the remainder of $x^2+x$ modulo $M$, the condition reads $\deg r\le m-d-1=\deg\rho-1$. Let $U$ be the set of such $x$; it is an $\F_2$-space containing $V_0$ and the space $E$ of $x\in A_{<m}$ with $x^2+x\equiv0\pmod M$, which has dimension $\omega(M)$ (Chinese remainders).

\emph{$U=E+V_0$.} Let $x\in U$ with remainder $r$. Since $\rho\mid M$, $r$ modulo $\rho$ lies in the image of $y\mapsto y^2+y$ on $A/\rho$, whose kernel has $2^{\omega(\rho)}=4$ elements. If $\deg\rho=2$ (alphabet $P$) this image is zero and $\deg r\le1$, so $r=0$. If $\deg\rho=3$ it has two elements, $0$ and $T^2+T$, and $\deg r\le2$, so $r\in\{0,T^2+T\}$; in the second case $x+T\in E$ and $T\in V_0$.

\emph{Conclusion.} The annihilator of $\mathrm{Im}\,L_g$ is therefore the image of $E$ in $\Pi$, namely $E/(E\cap V_0)$; and $E\cap V_0=\{0,1\}$, because an $x$ of degree $\le1$ with $M\mid x^2+x$ satisfies $x^2+x=0$ ($m\ge3$). It has dimension $\omega(M)-1$. For $Q^e\,\|\,M$, let $e_Q\in E$ be the idempotent congruent to $1$ modulo $Q^e$ and to $0$ modulo $M/Q^e$; the $e_Q$ span $E$. If $t/M=c+a/Q^e+b/(M/Q^e)$ is the partial fraction decomposition, then $te_Q/M-a/Q^e$ is a polynomial, so $[T^{-1}](te_Q/M)=\psi_Q(t)$. Thus $\mathrm{Im}\,L_g$ is the intersection of the kernels of the $\psi_Q$, of codimension $\omega(M)-1$ in $A_{\le d}$; hence $\dim\ker L_g=d-(d+1-(\omega(M)-1))=\omega(M)-2$.
\end{proof}

\begin{rules} (E1) If $Q=T+c$ divides $M$ exactly once, $M=QN$, then $\psi_Q(t)=t(c)/N(c)$. (E2) Let $\Phi=T^2+T+1$, with root $\omega\in\F_4$; if $\Phi$ divides $M$ exactly once, $M=\Phi N$, then $\psi_\Phi(t)=\mathrm{Tr}_{\F_4/\F_2}\bigl(t(\omega)/N(\omega)\bigr)$. (E3) If $Q$ divides $g$ and does not divide $\rho$, and $t=g+1+\delta s$ with $s\in A$, then $t/M=1/\rho+(1+\delta s)/(\rho g)$, so $\psi_Q(t)=\langle1/\rho\rangle_Q+\langle\delta s/\rho\rangle_Q$, where for a rational function $r$ without pole at $Q$ we write $\langle r\rangle_Q=[T^{-1}](\text{$Q$-primary part of }r/g)$, an $\F_2$-linear form in $r$.
\end{rules}

\section{Two prime factors}
\begin{thm}[two prime factors]\label{B} Let $g\in\F_2[T]$ be coprime to $T(T+1)$ with at most two distinct irreducible factors. Then $g$ is the continuant of a word all of whose letters have degree $1$ or $2$; equivalently, there is $f$ coprime to $g$ with $\deg f<\deg g$ such that all partial quotients of $g/f$ have degree $1$ or $2$. More precisely $g=K(w)$ for a word $w$ of one of the following forms: $w$ over $\{T,T+1\}$; $w$ over $A_2$ or over $A_3$; $w=x\,v$ with $v$ over $A_j$ ($j=2$ or $3$) and $x$ a letter outside $A_j$.
\end{thm}
For irreducible $g$ this is the theorem of Mesirov and Sweet~\cite{MS}, who state that their conjecture remains open for reducible denominators. For a power of a non-linear irreducible, the existence of a word over $\{T,T+1\}$ is contained in Lauder's thesis~\cite[Prop.~3.17]{Lthesis} (orthogonal multiplicity $2$). For $g$ split into linear factors, Lauder~\cite[Prop.~8]{LFFA} proves the conclusion of the conjecture.

\noindent\textbf{Two distinct factors: what was known.} Petit and Quisquater~\cite[Prop.~5 with Section~2.4]{PQ} prove: if $g=QQ'$ with $Q,Q'$ distinct non-linear irreducibles and $\deg\bigl((T(T+1)Q')^{-1}\bmod Q\bigr)\le\deg Q-2$, then the linear system of Mesirov and Sweet for $g$ is solvable, so that $g$ is the denominator of a reduced fraction with all partial quotients linear. For such $g$ the $Q$-primary part of $1/(T(T+1)g)$ is $a/Q$ with $a=(T(T+1)Q')^{-1}\bmod Q$, and $[T^{-1}](a/Q)=0$ means $\deg a\le\deg Q-2$; so their condition is exactly $\psi_Q^{P}(t_0)=0$, i.e.\ $x_1+x_2=0$ in the proof below. The first branch of that proof (a word over $\{T,T+1\}$ when $x_1+x_2=0$), for squarefree $g=QQ'$, is thus their result. Theorem~\ref{A} adds that the condition is also necessary, and extends it to $g=Q^aQ'^b$. The contribution of Theorem~\ref{B} is: (i) arbitrary powers $Q^aQ'^b$; (ii) the denominators with $x_1+x_2=1$, which by Theorem~\ref{A} have no expansion with all partial quotients linear, and for which the proof produces a word with letters of degree $1$ and $2$.
\begin{proof} For $s\in\{0,1\}$ and an alphabet $W$, put $t_s=g+1+\delta_Ws$, of degree $d$. By Proposition~\ref{crit}, a solution $f\in A_{<d}$ of $L_g(f)=t_0$ gives a word over $W$ with continuant $g$. Let $f$ be a solution of $L_g(f)=t_1$, i.e.\ $R_W(f,g)=\delta_W$, with $W=A_2$ or $A_3$. If $h=\gcd(f,g)$, the formula in the proof of Proposition~\ref{crit}(b) gives $h\,(R_W(f/h,g/h)+1)=\delta_W+1\in\{T,T+1\}$, so $h=1$ since $g$ is coprime to $T(T+1)$. Then $\sum_iD(a_i)q_{i-1}=\delta_W$, of degree $1$; the term of index $i$, if nonzero, has degree $\ge1+\deg q_{i-1}$, so only $i=1$ contributes: $D(a_i)=0$ for $i\ge2$ and $D(a_1)=\delta_W$. Since $\deg D(a)=\deg a$ for $\deg a\ge3$, $a_1$ is a letter, outside $W$. The word $a_1a_2\cdots a_r$ has the announced form $x\,v$. It therefore suffices to find $W$ and $s$ with $\psi_Q(t_s)=0$ for every $Q\mid\rho_Wg$ (Theorem~\ref{A}). Since $\deg t_s=d\le m-2$, the sum of the $\psi_Q(t_s)$ vanishes.

\emph{Places of $\rho$.} We have $g(0)=g(1)=1$. By (E1): for $P$, $\psi_T(t_0)=\psi_{T+1}(t_0)=0$; for $A_2$ ($\delta=T$), $\psi_T(t_s)=t_s(0)/(\Phi(0)g(0))=0$; for $A_3$ ($\delta=T+1$), $\psi_{T+1}(t_s)=t_s(1)/(\Phi(1)g(1))=0$.

\emph{One prime factor.} For the alphabet $P$ and $s=0$, the conditions at $T$ and $T+1$ hold, and the remaining one holds by the zero-sum relation.

\emph{Two prime factors $Q,Q'$.} Choose $Q\ne\Phi$ and put $x_1=\langle1/T\rangle_Q$, $x_2=\langle1/(T+1)\rangle_Q$, $x_5=\langle1/\Phi\rangle_Q$, $x_6=\langle T/\Phi\rangle_Q$. By (E3) and the identities $\frac1{T(T+1)}=\frac1T+\frac1{T+1}$, $\frac1{T\Phi}=\frac1T+\frac{T+1}{\Phi}$, $\frac1{(T+1)\Phi}=\frac1{T+1}+\frac T\Phi$:
\[\psi_Q^{P}(t_0)=x_1+x_2,\qquad\psi_Q^{A_2}(t_s)=x_1+x_5+x_6+s\,x_5,\qquad\psi_Q^{A_3}(t_s)=x_2+x_6+s\,x_5 .\]
If $x_1+x_2=0$, the alphabet $P$ works with $s=0$ (the condition at $Q'$ follows from the zero sum). Otherwise $x_2=x_1+1$; put $u=x_1+x_6$, $v=x_5$, so that $\psi_Q^{A_2}(t_s)=u+v+sv$ and $\psi_Q^{A_3}(t_s)=u+1+sv$.

\emph{Case $\Phi\mid g$} (then $Q'=\Phi$). For $A_2$ and $A_3$ the places of $\rho g$ are $T$ or $T+1$, $\Phi$ and $Q$; the first condition holds, and those at $\Phi$ and at $Q$ are equal by the zero sum. If $u=0$, $A_2$ works with $s=1$; if $u=1$, $A_3$ works with $s=0$.

\emph{Case $\Phi\nmid g$.} We also need $\psi_\Phi(t_s)=0$; the condition at $Q'$ then follows from the zero sum. Let $\gamma=g(\omega)\in\{1,\omega,\omega^2\}$. By (E2), $\psi_\Phi^{A_2}(t_s)=\mathrm{Tr}\bigl((\gamma+1+\omega s)/(\omega\gamma)\bigr)$ and $\psi_\Phi^{A_3}(t_s)=\mathrm{Tr}\bigl((\gamma+1+\omega^2s)/(\omega^2\gamma)\bigr)$, with $\mathrm{Tr}(1)=0$, $\mathrm{Tr}(\omega)=\mathrm{Tr}(\omega^2)=1$. This gives the values of $s$ for which the condition at $\Phi$ holds:
\begin{center}\begin{tabular}{lccc}\toprule
&$\gamma=1$&$\gamma=\omega$&$\gamma=\omega^2$\\\midrule
$A_2$&$s=0$ and $s=1$&$s=0$&$s=1$\\
$A_3$&$s=0$ and $s=1$&$s=1$&$s=0$\\\bottomrule\end{tabular}\end{center}
If $\gamma=1$: $u=0$ gives $A_2$, $s=1$; $u=1$ gives $A_3$, $s=0$. If $\gamma=\omega$: $\psi_Q^{A_2}(t_0)=u+v$ and $\psi_Q^{A_3}(t_1)=u+v+1$, and one of the two vanishes. If $\gamma=\omega^2$: $\psi_Q^{A_2}(t_1)=u$ and $\psi_Q^{A_3}(t_0)=u+1$, and one of the two vanishes.
\end{proof}

\section{Numerical checks}
\begin{itemize}
\item Lemma~\ref{tel} and Corollary~\ref{mixed} for $W=P$: $4\,469\,554$ words of degree $\le13$, and $174\,762$ coprime pairs with $\deg g\le9$ (arbitrary partial quotients): no discrepancy.
\item Theorem~\ref{five}: for each of the five alphabets and $\deg g\le9$, the number of solutions of $R=0$ coprime to $g$ equals the number of pairs with partial quotients in the alphabet ($1022$ for $P$, $681$ for each $A_j$). For $\deg g\le10$: no solution of $R=0$ that is not coprime to $g$; the observed numbers of solutions per $g$ are $1,2,4,8$ only.
\item Hypothesis (H): checked for all $a$ of degree $1$ to $8$.
\item Theorem~\ref{A}: for the five alphabets, all $g$ of degree $2$ to $10$ and $t=g+1+\delta s$, $s\in\{0,1,T,T+1\}$: solvability of $L_g(f)=t$ by Gaussian elimination agrees with the residue criterion in all $40\,880$ cases; $\dim\ker L_g=\omega(\rho g)-2$ in all cases.
\item Theorem~\ref{B}: enumeration of the words of the stated forms, for all degrees $4\le d\le22$. Every $g$ coprime to $T(T+1)$ with at most two distinct irreducible factors is reached (in degree $22$: $190\,743$ with one factor, $359\,205$ with two factors coprime to $\Phi$, $72\,877$ of the form $\Phi^aQ^b$; none missing). The ancillary file \texttt{verify\_two\_prime\_factors.py} (pure Python, no arguments) redoes this check for $4\le d\le20$ ($343\,781$ polynomials of the class, none missing).
\item Proportion of monic $g$ of degree $d$ reached by at least one of the five alphabets: $0.906$ ($d=6$), $0.747$ ($10$), $0.674$ ($14$), $0.616$ ($18$), $0.572$ ($22$).
\end{itemize}

\section{Scope}
For five alphabets these statements give a membership criterion that is linear over $\F_2$, and for an arbitrary word with letters of degree $1$ or $2$ five affine functions of $f$ equal to sums of continuants of prefixes. Theorem~\ref{B} establishes the conclusion of the Mesirov--Sweet conjecture for the denominators coprime to $T(T+1)$ with two distinct irreducible factors; among them, the squarefree ones admitting an expansion with linear partial quotients are covered by Petit and Quisquater~\cite{PQ}. It does not prove that every $g$ is the continuant of a word with letters of degree $1$ or $2$: for three or more prime factors, and for $g$ divisible by $T$ or $T+1$, the word forms used here do not suffice (in degree $22$, $31.6\,\%$ of the $g$ coprime to $T(T+1)$ with at least three distinct irreducible factors are not reached by them). The conjecture itself has been verified by computer up to degree $33$~\cite{NG33}. To the author's knowledge the cases (i) and (ii) listed after Theorem~\ref{B} were not known; prior art has only been searched in a targeted way, and nothing in this note has been checked by a third party.

\end{document}